\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=23mm,vmargin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Entropy constants for random walks and permutations on paths and boxes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\Ent}{Ent}

\newcommand{\E}{\mathbb E}
\newcommand{\ka}{\kappa}
\newcommand{\ks}{\kappa_{\rm perm}}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title{Entropy constants for random walks and\\ permutations on paths and boxes}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
Bristiel and Caputo asked whether the interchange process on a rectangular
box has the same entropy constant as a single particle. The $2\times2$
square already gives a counterexample. On every binary cube with $n\ge4$
vertices the ratio of the two constants is at most $n\log n/(2\log(n!))$,
which tends to $1/2$.
We prove that the single-particle entropy constant equals the spectral
gap on all cycles of length at least four, all paths and all rectangular
boxes. For adjacent transpositions on $n$ sites we prove a sharp entropy
inequality with edge weights $i(n-i)$. This gives equality of the two
constants on unit-weight paths of two and three sites and a lower bound
for longer paths.
\end{abstract}

\section{Two comparisons}

An edge update chooses uniformly between keeping the two endpoint labels
in place and interchanging them. Tracking one label gives a random walk.
Bristiel and Caputo \cite[Section~1.4]{BC} raised two questions about
such updates. When does the entropy constant for one particle equal
the spectral gap? When does the entropy constant for the full permutation
equal the one-particle constant? They suggested paths and rectangular
boxes for both comparisons, and cycles of length greater than three
for the first. Their mean-field calculation already shows a strict
separation between the permutation and one-particle constants on
complete graphs with at least three vertices \cite[Remark~1.10]{BC}.
We show that a product of two copies of the two-point space also
separates the two constants.

Let $G=(V,E)$ be a finite simple graph on $n\ge2$ vertices with positive
edge update rates $w_e$. Omitted weights are one. We use natural logarithms
and set $\Phi(s)=s\log s$ for $s>0$, $\Phi(0)=0$. For a probability
measure $\rho$ on a finite set, write
\[
 \Ent_\rho(g)=\rho[\Phi(g)]-\Phi(\rho[g]),\qquad
 \psi(s,t)=\frac{\Phi(s)+\Phi(t)}2-\Phi\left(\frac{s+t}2\right).
\]
Write $\nu$ and $\mu$ for the uniform laws on $V$ and on the permutations
$S_V$, respectively. A permutation $\sigma$ puts label $\sigma(x)$ at
$x$. Let $\sigma^e$ exchange the labels on $e$ and put
$f^e(\sigma)=f(\sigma^e)$. The two energies are
\begin{align*}
 \B_{G,w}(g)&=\frac2n\sum_{e=\{x,y\}\in E}w_e\psi(g(x),g(y)),\\
 \D_{G,w}(f)&=\sum_{e\in E}w_e\,\mu[\psi(f,f^e)].
\end{align*}
Define $\ka(G,w)$ and $\ks(G,w)$ as the largest constants for which
\[
 \ka(G,w)\Ent_\nu(g)\le \B_{G,w}(g),\qquad
 \ks(G,w)\Ent_\mu(f)\le \D_{G,w}(f)
\]
hold for all nonnegative $g$ and $f$, respectively. These are
$\ka[\alpha]$ and $\ka[\alpha,S_V]$ of \cite[(1.5), (1.15)]{BC}
with $\alpha_e=w_e$ and all other block rates zero. The corresponding
walk has jump rates $c_{xy}=w_{\{x,y\}}/2$ along edges.

For a fixed label $b$, the function $f(\sigma)=g(\sigma^{-1}(b))$ has
the same entropy as $g$. Each endpoint has probability $1/n$ of holding
$b$, so the energies also agree. Thus
\begin{equation}\label{eq:order}
 \ks(G,w)\le \ka(G,w)\le \lambda(G,w),
 \qquad
 \lambda(G,w)=\min_{\substack{\nu[u]=0\\u\ne0}}
 \frac{\sum_{e=\{x,y\}\in E}w_e(u(x)-u(y))^2}{2\sum_{x\in V}u(x)^2}.
\end{equation}
Here $\lambda$ is the walk's spectral gap for connected $G$. The second
inequality follows by taking $g=1+\epsilon u$ and using
\[
 \Ent_\nu(g)=\tfrac12\epsilon^2\nu[u^2]+O(\epsilon^3),\qquad
 \psi(g(x),g(y))=\tfrac18\epsilon^2(u(x)-u(y))^2+O(\epsilon^3).
\]

We write $P_n$ for the path on $1,\dots,n$ and $C_N$ for the cycle on
$\mathbb Z/N\mathbb Z$. Our boxes are Cartesian products of paths with
no boundary identifications.
\begin{theorem}[Binary cubes]\label{thm:cube}
Let $Q_d=P_2^{\square d}$, $d\ge2$, and $n=2^d$. Then
\[
 \ks(Q_d)\le\frac{n\log n}{2\log(n!)}<1=\ka(Q_d).
\]
In particular $\ks(Q_2)\le\log(16)/\log(24)$.
\end{theorem}

\begin{theorem}[One particle]\label{thm:one}
For the following graphs the entropy constant equals the spectral gap,
with values
\begin{align*}
 \ka(C_N)&=1-\cos(2\pi/N) &&(N\ge4),\\
 \ka(P_n)&=1-\cos(\pi/n) &&(n\ge2),\\
 \ka(P_{m_1}\square\cdots\square P_{m_d})
 &=\min_{1\le j\le d}\{1-\cos(\pi/m_j)\}
 &&(d\ge1,\ m_j\ge2).
\end{align*}
\end{theorem}

\begin{theorem}[Adjacent transpositions]\label{thm:path}
With update rate $w_i=i(n-i)$ on $\{i,i+1\}$, for every $n\ge2$,
\[
 \ks(P_n,w)=\ka(P_n,w)=1.
\]
Consequently, for unit rates,
\begin{equation}\label{eq:path}
 \frac{1}{\lfloor n^2/4\rfloor}\le\ks(P_n)\le\ka(P_n)=1-\cos(\pi/n).
\end{equation}
The bounds coincide for $n=2,3$.
\end{theorem}

The bounds in \eqref{eq:path} leave a gap for unit rates when $n\ge4$.
The cube argument uses only tensorization and a point mass.
For one particle we reduce the cycle problem to a sharp bound on
the mean product of neighboring values. We give a direct Fourier proof
inspired by Frank and Ivanisvili \cite{FI} and a short deduction from
their hypercontractivity estimate. For permutations on a path the
key estimate compares the information in a single label with the
information lost by forgetting the order of a pair.
Appendix~\ref{app:weights} gives a second one-particle path argument
that extends to symmetric rates nonincreasing toward the center.

\section{The cube obstruction}

We record the entropy formula used throughout. For $g\ge0$,
\begin{equation}\label{eq:dual}
 \Ent_\rho(g)=\sup_h\big\{\rho[gh]-\rho[g]\log\rho[e^h]\big\},
\end{equation}
where $h$ ranges over real functions. For $\rho[g]>0$ this follows by
integrating $a\log(a/b)-a+b\ge0$ with $a=g/\rho[g]$,
$b=e^h/\rho[e^h]$, then taking $h=\log(g+\epsilon)$ and letting
$\epsilon\downarrow0$. Both sides vanish if $\rho[g]=0$.
In particular entropy is convex and positively homogeneous in $g$.

For a product measure on $X\times Y$ write $\E_X,\E_Y$ for the
coordinate averages. The chain rule and convexity give
\[
 \Ent_{X,Y}(g)=\E_X\Ent_Y(g)+\Ent_X(\E_Y g)
 \le \E_X\Ent_Y(g)+\E_Y\Ent_X(g).
\]
On $G\square H$ the one-particle energy is exactly the sum of the
two averaged coordinate energies. Applying this inequality to the two
uniform laws and testing functions of just one coordinate yields
\begin{equation}\label{eq:product}
 \ka(G\square H)=\min\{\ka(G),\ka(H)\}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:cube}]
On $P_2$ the one-particle energy is the entropy itself. Hence
\eqref{eq:product} gives $\ka(Q_d)=1$.
The point mass, an extremizer in the mean-field setting
\cite[Theorem~1.9]{BC}, will serve as a test here. Take $f$ to be the
indicator of a fixed permutation. Its entropy
is $\log(n!)/n!$. For each edge the only two contributing permutations
are the chosen one and its image under that transposition. Thus the
edge contributes $2\psi(1,0)/n!=\log(2)/n!$. The cube has $nd/2$ edges,
giving the asserted bound since $d\log 2=\log n$. Pairing factors gives
\[
 n!=\prod_{i=1}^{n/2}\big(n+(i-1)(n-i)\big)>n^{n/2},
\]
with strict inequality already at $i=2$. Finally,
$n\log n-n+1\le\log(n!)\le n\log n$ by integral comparison, so the
upper bound tends to $1/2$.
\end{proof}

\section{One particle on the cycle}

Write $M$ for the uniform average on $C_N$, $\|x\|_p=(M|x|^p)^{1/p}$
and $\ip{x}{y}=M(xy)$ for real vectors. Put
\[
 \lambda=1-\cos(2\pi/N),\qquad (Sx)_j=x_{j+1},\qquad
 K=(S+S^{-1})/2,\qquad A=(I+S)/2 .
\]
Our basic estimate is
\begin{equation}\label{eq:productcycle}
 M(x_jx_{j+1})=\ip{x}{Kx}\le\|x\|_{2-\lambda}^2
 \qquad (x\ge0,\ N\ge4).
\end{equation}

\subsection{From neighboring products to entropy}

The averaging map $A$ preserves $M$, and the definition of $\psi$ gives
\[
 \B_{C_N}(g)=2\big(\Ent_M(g)-\Ent_M(Ag)\big).
\]
Put $p=2-\lambda$. For arbitrary real $h$, inserting $x_j=\exp(h_j/p)$
into \eqref{eq:productcycle} gives
\[
 M\exp(2A^*h/p)=M(x_{j-1}x_j)\le(Me^h)^{2/p}.
\]
For $g\ge0$ with $Mg=1$ it follows that
\[
 M((Ag)h)-\log Me^h
 \le \frac p2\left(\tfrac2p M(g A^*h)-\log M\exp(2A^*h/p)\right)
 \le \frac p2\Ent_M(g).
\]
Taking the supremum in \eqref{eq:dual} and using homogeneity gives
$\Ent_M(Ag)\le(p/2)\Ent_M(g)$ for all $g\ge0$. Thus the desired
lower bound is $2-p=\lambda$.

\subsection{A third moment estimate}

To prove \eqref{eq:productcycle} we use the decomposition into first and
higher harmonics and the cotangent summation of Frank and Ivanisvili
\cite[Section~2, especially Lemma~3]{FI}. We include the details to
give a direct proof of the entropy inequality.

\begin{lemma}\label{lem:moment}
Let $N\ge4$, $Mu=0$, $V=M(u^2)$ and
$Q=\ip{u}{(I-K)u}/\lambda - V$. Then
\[
 Q\ge0,\qquad |M(u^3)|\le 3V\sqrt Q .
\]
\end{lemma}
\begin{proof}
The powers of $\chi_j=e^{2\pi\mathrm i j/N}$ from $0$ to $N-1$ form
an orthonormal basis for the uniform complex inner product, by summing
a geometric progression. Decompose $u=F+G$ into its frequencies $\pm1$
and its frequencies $2,\dots,N-2$. Both vectors are real. Write
$r=\|F\|_2$, $t=\|G\|_2$, so $V=r^2+t^2$.
On $\chi^k$, the operator $I-K$ has eigenvalue
$1-\cos(2k\theta)$, where $\theta=\pi/N$. Parseval's identity gives
\[
 Q=\sum_{k=2}^{N-2} b_k|\widehat G(k)|^2,\qquad
 b_k=\frac{\sin((k-1)\theta)\sin((k+1)\theta)}{\sin^2\theta}
 \ge b_2=1+2\cos(2\theta),
\]
since $\cos(2k\theta)$ is largest in this range at the two ends.
In particular $t^2\le Q/b_2\le Q$. Cauchy--Schwarz applied to the Fourier
expansion yields $\|G\|_\infty^2\le Q\sum_{k=2}^{N-2}b_k^{-1}$, where
\begin{align*}
 \sum_{k=2}^{N-2}b_k^{-1}
 &=\frac{\tan\theta}{2}\sum_{k=2}^{N-2}
 \big(\cot((k-1)\theta)-\cot((k+1)\theta)\big)\\
 &=\tan\theta\big(\cot\theta+\cot(2\theta)\big)
 =\frac{3-\tan^2\theta}{2}\le\frac32.
\end{align*}

Write $F=z\chi+\bar z\chi^{-1}$. Then $r^2=2|z|^2$,
$\|F\|_\infty\le\sqrt2r$ and $M(F^3)=0$. If $N=4$, $G$ is a
multiple of the alternating sign vector, so $M(FG^2)=M(G^3)=0$
and $|M(F^2G)|\le r^2t=r^2\sqrt Q$. For $N\ge5$, the frequencies
$\pm2$ of $F^2-r^2$ are distinct, with coefficients of modulus $|z|^2$.
Thus $|M(F^2G)|\le\|F^2-r^2\|_2t=r^2t/\sqrt2$.

For $N\ge6$ we have $b_2\ge2$. Using the two sup norm estimates yields
\[
 \frac{|M(u^3)|}3
 \le \frac{r^2t}{\sqrt2}+\sqrt2rt^2+\frac{\sqrt{3Q/2}}3t^2
 \le\sqrt Q\left(\frac{r^2}2+rt+\frac{t^2}2\right)
 \le\sqrt Q\,V.
\]
For $N=5$, $G$ has only frequencies $\pm2$, so $M(G^3)=0$
and $\|G^2-t^2\|_2=t^2/\sqrt2$. Since $b_2=(1+\sqrt5)/2>3/2$,
\[
 \frac{|M(u^3)|}3\le\frac{r^2t+rt^2}{\sqrt2}
 \le\sqrt Q\,\frac{r^2+rt}{\sqrt3}
 \le\sqrt Q\, V ,
\]
using $r^2+rt\le3V/2$. This covers all cases.
\end{proof}

\subsection{A power inequality}

\begin{lemma}\label{lem:power}
For $N\ge4$, $1\le p\le2$ and $x\ge0$ on $C_N$,
\begin{equation}\label{eq:power}
 \|x\|_p^2\ge M(x^2)-\frac{2-p}{\lambda}\ip{x}{(I-K)x}.
\end{equation}
In particular $p=2-\lambda$ gives \eqref{eq:productcycle}.
\end{lemma}
\begin{proof}
By continuity we take $1<p<2$, and assume $x$ is nonzero.
Put $c=p-1$, $a=Mx$, $u=x-a$, and let $V,Q$ be as in
Lemma~\ref{lem:moment}. By homogeneity normalize
$a^2+cV=1$. Then the right side of \eqref{eq:power} is
$1-(1-c)Q$. Write $d=1-a\ge0$.

The fourth derivative of $s^p$ is positive on $(0,\infty)$,
so the Taylor polynomial of degree three at $1$ is a lower bound
there, and at zero by continuity. Using also the tangent line to
$y^{2/p}$ at $1$ gives
\begin{align*}
 \|x\|_p^2&\ge1+\frac2p\big(M(x^p)-1\big)\\
 &\ge1-2d+c M\big((x-1)^2\big)-\frac{c(1-c)}3 M\big((x-1)^3\big)\\
 &=1-(1-c)\left(\frac c3 M(u^3)-d^2(a+cd/3)\right).
\end{align*}
The last line uses $M((x-1)^3)=M(u^3)-3dV-d^3$ and $cV=d(1+a)$.

By Lemma~\ref{lem:moment}, $c M(u^3)/3\le cV\sqrt Q$.
If $\sqrt Q\ge cV$, this is at most $Q$. Otherwise, in the notation
of the previous proof, $|z|=|M(x\bar\chi)|\le a$ by nonnegativity
and $t^2\le Q$. Hence
\[
 V=r^2+t^2\le2a^2+Q<2a^2+(1-a^2)^2=1+a^4\le1+a .
\]
Since $cV=d(1+a)$, this implies $d\le c$. Completing the square gives
\[
 cV\sqrt Q\le Q+\frac{c^2V^2}4
 =Q+d^2(a+d^2/4)\le Q+d^2(a+cd/3).
\]
This proves \eqref{eq:power}.
\end{proof}

\begin{remark}
There is a short alternative proof of Lemma~\ref{lem:power} using the
sharp logarithmic Sobolev theorem of Frank and Ivanisvili
\cite[Theorem~1 and Remarks~(c), (g)]{FI}. For $1<p<2$ choose
$s>0$ so that $e^{-2s\lambda}=p-1$. Their hypercontractivity bound
with terminal exponent $2$ gives $\|e^{-s(I-K)}x\|_2\le\|x\|_p$.
The secant of $y\mapsto e^{-2sy}$ through $0,\lambda$ is
$1-(2-p)y/\lambda$. By convexity it lies below the exponential at
$0$ and throughout $[\lambda,\infty)$, which together contain the
spectrum of $I-K$. Comparing quadratic forms thus bounds the right
side of \eqref{eq:power} by $\|e^{-s(I-K)}x\|_2^2$.
\end{remark}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:one}]
The cycle lower bound follows from Lemma~\ref{lem:power} and the
entropy argument above. The matching upper bound follows from
\eqref{eq:order} with $u_j=\cos(2\pi j/N)$.
Reflecting a function on $P_n$ to
\[
 (g_1,\dots,g_n,g_n,\dots,g_1)
\]
on $C_{2n}$ preserves entropy. Each path edge occurs twice and the two
extra edges join equal values, so the normalized energy is preserved
as well. This proves the path lower bound. The function
$u_j=\cos((j-\tfrac12)\pi/n)$, $1\le j\le n$, reflects to a first
harmonic. Its mean is zero and its Rayleigh quotient is $1-\cos(\pi/n)$
by the same edge count. Finally \eqref{eq:product} proves the box
formula. Using this cosine on a minimizing coordinate gives the matching
Rayleigh quotient for the box.
\end{proof}

\section{Weighted adjacent transpositions}

For a probability law $P$ and a reference law $P_0$ of full support on
a finite space, denote the relative entropy of an observation $Y$ by
\[
 D_Y=\sum_y P(Y=y)\log\frac{P(Y=y)}{P_0(Y=y)}
     =\sup_{h>0}\{\E_P\log h(Y)-\log \E_0 h(Y)\}.
\]
We omit terms of zero mass. The second equality is \eqref{eq:dual}
applied to the density of the observed law. Factoring the probabilities
into marginal and conditional probabilities gives the chain rule
$D_{Y,Z}=D_Y+D_{Z\mid Y}$, where the latter term averages the relative
entropy of the two conditional laws over the actual law of $Y$.

\begin{lemma}[Order of a pair]\label{lem:pair}
Let $(A,B)$ be any random ordered pair of distinct labels from an
$m$-element set, $m\ge2$, with the uniform ordered pair as reference.
Set $U=\{A,B\}$ and $\delta=D_{A,B}-D_U$. Then
\begin{equation}\label{eq:orientation}
 D_A-D_{B\mid A}\le (m-1)\delta .
\end{equation}
\end{lemma}
\begin{proof}
For $x,y>0$ we first prove
\begin{equation}\label{eq:scalar}
 \left(\frac{x^{2/m}+y^{2/m}}2\right)^m
 \le xy+\frac{(x-y)^2}{2m}.
\end{equation}
Set $2u=\log(x/y)$ and let $T$ be the average of $m$ independent
uniform signs. Dividing the left side by $xy$ gives
$\cosh(2u/m)^m=\E\cosh(2uT)$ by independence and symmetry.
Since $|T|\le1$ and $\E T^2=1/m$, termwise comparison in the power
series bounds this by
$1+(\cosh(2u)-1)/m=1+(x-y)^2/(2mxy)$.

Average \eqref{eq:scalar} over all unordered pairs of entries of a
positive vector $(x_a)$. Using
$\sum_{a<b}(x_a-x_b)^2=m\sum_a x_a^2-(\sum_a x_a)^2$ gives
\[
 \E_0\left(\frac{x_A^{2/m}+x_B^{2/m}}2\right)^m
 \le (\E_0 x_A)^2 .
\]
Under the reference law the order given $U$ is a fair coin. Conditional
expectation followed by H\"older's inequality therefore gives, for any
positive function $y$ of $U$,
\[
 \E_0[x_A^{2/m}y_U^{(m-1)/m}]
 \le(\E_0 x_A)^{2/m}(\E_0 y_U)^{(m-1)/m}.
\]
Test the variational formula for $D_{A,B}$ with the product on the
left, then take separate suprema over $x$ and $y$. We obtain
$2D_A+(m-1)D_U\le mD_{A,B}$, which is \eqref{eq:orientation}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:path}]
Normalize a nonzero $f\ge0$ by $\mu[f]=1$ and take $P=f\mu$,
$P_0=\mu$. Write $X_i=\sigma(i)$, $e_i=\{i,i+1\}$, and
\[
 A_i=D_{X_i\mid X_1,\dots,X_{i-1}},\qquad
 B_i=\mu[\psi(f,f^{e_i})]\quad(i<n),
\]
with $A_n=0$ because the last label is determined. Thus
$\sum_i A_i=\Ent_\mu(f)$.

The term $B_i$ is the average relative entropy of the order of the pair
at $i,i+1$ given all other labels, relative to a fair coin. Indeed, on
an orbit $\{\sigma,\sigma^{e_i}\}$ with density values $s,t$ and
$s+t>0$, the two probabilities are $s/(s+t),t/(s+t)$. Multiplying
their relative entropy by the orbit mass $(s+t)/n!$ gives
$2\psi(s,t)/n!$, exactly the orbit contribution to $B_i$.

Given a prefix of length $i-1$, the reference law on the next two
labels is uniform without replacement from $m=n-i+1$ labels.
Apply Lemma~\ref{lem:pair} conditionally and average over the prefix.
The quantity $\delta$ measures the bias of the order given the prefix
and the unordered pair. Conditioning further on the suffix can only
increase this averaged relative entropy, by convexity with the same
fair coin as reference. Thus
\[
 A_i-A_{i+1}\le(n-i)B_i.
\]
Multiplying by $i$ and summing gives
\[
 \Ent_\mu(f)=\sum_{i=1}^{n-1}i(A_i-A_{i+1})
 \le\sum_{i=1}^{n-1}i(n-i)B_i .
\]
Homogeneity includes arbitrary $f\ge0$. For sharpness take
$u_i=i-(n+1)/2$ in \eqref{eq:order}. Both
$\sum_{i=1}^{n-1}i(n-i)$ and $2\sum_{i=1}^n u_i^2$ equal
$n(n^2-1)/6$. This proves equality for both constants. The maximum
weight is $\lfloor n^2/4\rfloor$, so comparison with unit weights and
Theorem~\ref{thm:one} give \eqref{eq:path}.
\end{proof}

For $P_3$ there is also a direct connection with the cycle calculation.
The two adjacent transpositions generate $S_3$, and each permutation
has two distinct neighbors. The resulting graph is therefore a six-cycle.
Each undirected edge occurs twice in the permutation energy, giving
precisely $\B_{C_6}$ and the value $1-\cos(2\pi/6)=1/2$.

\appendix
\section{One particle on paths with symmetric rates}\label{app:weights}

We give a second path argument that allows the update rates to decrease
toward the center. It reveals the two ends at each step. All entropy
comparisons in this appendix concern a single label.

\begin{theorem}\label{thm:symmetric}
Suppose $w_i=w_{n-i}$ and $w_1\ge\cdots\ge w_L>0$, where
$L=\lfloor n/2\rfloor$. Then the single-particle entropy constant
$\ka(P_n,w)$ equals the spectral gap $\lambda(P_n,w)$.
\end{theorem}

\begin{lemma}\label{lem:end}
Let $m\ge4$, $p>1$, $p\ge m/4$, $q=2p-1$. For $x,y,z\ge0$,
\begin{equation}\label{eq:end}
 2\left(\frac{x+z}2\right)^q+2\left(\frac{y+z}2\right)^q+(m-4)z^q
 \le m\left(\frac{x^p+y^p+(m-2)z^p}{m}\right)^{q/p}.
\end{equation}
\end{lemma}
\begin{proof}
By homogeneity and continuity take $z=1$. At fixed $R=x^p+y^p>0$
maximize $F(s)+F(R-s)$ over $R/2\le s=x^p\le R$, where
$F(s)=2((1+s^{1/p})/2)^q$. Since
\[
 F'(x^p)=\frac qp\left(\frac{(1+x)^2}{4x}\right)^{p-1},
\]
the derivative of the sum on the interior has the sign of
$x+x^{-1}-y-y^{-1}=(x-y)(xy-1)/(xy)$. The product $xy$ decreases to
zero. Thus the maximum occurs at $x=y$ for $R\le2$ and at $xy=1$ for
$R>2$.

On $0<R\le2$ the derivative in $R$ of the maximized left side is
$F'(R/2)\ge q/p$, whereas the derivative of the right side is at most
$q/p$. The sides agree at $R=2$, proving this case including $R=0$
by continuity. For $R>2$ set $x=e^t$, $y=e^{-t}$, so
$R=2\cosh(pt)$ with $t>0$. Since $F'(x^p)=F'(y^p)$, the derivative
in $R$ of the maximized left side is $(q/p)\cosh(t/2)^{2(p-1)}$.
For it to be at most the derivative of the right side we need
\[
 \cosh(t/2)^{2p}\le 1+\frac2m(\cosh(pt)-1).
\]
Indeed, for $u\ge0$ we have
$\cosh(u)^{2p}\le1+p^{-1}\sinh^2(pu)$. The sides agree at zero. Comparing logarithmic derivatives
reduces to $p\sinh u\le\sinh(pu)\cosh((p-1)u)$, which follows from
convexity of $\sinh$ on $[0,\infty)$ and $\cosh((p-1)u)\ge1$. Apply this with $u=t/2$ and use $1/(2p)\le2/m$.
Integrating from $R=2$ finishes the proof.
\end{proof}

\paragraph{Revealing two endpoints.}
Let $X$ be a position among $m\ge4$ sites, with arbitrary law and
uniform reference. Let $A$ distinguish the first site, the last site
and the rest. Let $U$ distinguish the first two sites as a block, the
last two as a block and the rest. Set $C=(A,U)$.
Lemma~\ref{lem:end} says exactly that
$\|\E_0[g(A)\mid U]\|_q\le\|g(A)\|_p$ for $g\ge0$ in the reference
law. By H\"older, for positive $h,k$,
\[
 \E_0[h(A)^{1/p} k(U)^{1-1/q}]
 \le(\E_0 h(A))^{1/p}(\E_0 k(U))^{1-1/q}.
\]
The same variational argument as in Lemma~\ref{lem:pair} gives
$D_A/p+(1-1/q)D_U\le D_C$. Equivalently,
\begin{equation}\label{eq:loss}
 D_C-D_U\ge \frac{D_A}{2p}-\frac{D_C-D_A}{2(p-1)}.
\end{equation}
Here $D_C-D_A$ is the probability that $X$ avoids the endpoints
times the conditional relative entropy of the next endpoint observation
on the remaining $m-2$ sites. Also $D_C-D_U$ is the entropy lost by
averaging on the two end edges. Indeed, $C$ identifies each of the
four sites there and agrees with $U$ on the rest. For density values
$g_i=mP(X=i)$ each end edge $\{i,i+1\}$ contributes
$2\psi(g_i,g_{i+1})/m$ by the chain rule.

\begin{proof}[Proof of Theorem~\ref{thm:symmetric}]
Minimize the Rayleigh quotient in \eqref{eq:order} over nonzero
antisymmetric vectors $u_{n+1-i}=-u_i$, and denote the minimum by
$\gamma$. It is positive by connectedness and attained by compactness
on the unit sphere. We can take $u_1,\dots,u_L\ge0$ by replacing the
first half by absolute values and reflecting antisymmetrically. This
does not increase any squared edge difference. Write
$\Delta_i=u_i-u_{i+1}$ and use $w_0\Delta_0=0$.
The eigenvector equation is
\begin{equation}\label{eq:eigen}
 w_i\Delta_i-w_{i-1}\Delta_{i-1}=2\gamma u_i,\qquad 1\le i\le L,
\end{equation}
because the weighted Laplacian commutes with reflection and hence
preserves the antisymmetric subspace. The first $L$ entries are all
positive. Indeed, a zero there forces its neighbors in that half
to vanish by \eqref{eq:eigen}, including at the central boundary
where $u_{L+1}=0$ for odd $n$ and $u_{L+1}=-u_L$ for even $n$.
Thus $w_i\Delta_i$ is strictly increasing from zero. Since the rates
are nonincreasing up to the center, $0<\Delta_1<\cdots<\Delta_L$.

Let $g$ be a density for the uniform law on $P_n$, and give $X$ law
$P(X=i)=g_i/n$. Reveal successively for $j=1,\dots,L$ whether $X$
equals $j$, equals $n+1-j$ or lies elsewhere. Let $A_j$ denote the
conditional relative entropy of this observation given the previous
ones, averaged under $P$. Their sum is $\Ent_\nu(g)$, since the
observations determine $X$. Put $E_i=2\psi(g_i,g_{i+1})/n$.

For $j<L$ the remaining interval has $m=n+2-2j\ge4$ sites.
By symmetry $\Delta_{n-i}=\Delta_i$, so
$2u_j=\sum_{i=j}^{n-j}\Delta_i\ge(m-1)\Delta_j$. In particular
$p=u_j/\Delta_j\ge(m-1)/2>1$ satisfies $p\ge m/4$.
Apply \eqref{eq:loss} conditionally on $X$ being in this interval
and multiply by its probability. All terms vanish if the probability
is zero. Otherwise homogeneity converts the two conditional edge
losses into $E_j+E_{n-j}$. Since $p-1=u_{j+1}/\Delta_j$, this gives
\[
 w_j(E_j+E_{n-j})\ge
 \frac{w_j\Delta_j}{2u_j}A_j-
 \frac{w_j\Delta_j}{2u_{j+1}}A_{j+1}.
\]
At the final step two sites remain when $n$ is even, giving
$E_L=A_L$. For odd $n$ three sites remain and
$E_L+E_{n-L}\ge A_L/2$ by the three-site case of
Theorem~\ref{thm:path}. In either case the remaining weighted energy
is at least $w_L\Delta_L A_L/(2u_L)$. Summing and using
\eqref{eq:eigen}, every $A_j$ has coefficient $\gamma$. Hence
$\B_{P_n,w}(g)\ge\gamma\Ent_\nu(g)$, also for unnormalized functions
by homogeneity. Now $\gamma\le\ka(P_n,w)\le\lambda(P_n,w)\le\gamma$,
where the last inequality follows by restricting the Rayleigh quotient.
\end{proof}

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs and drafted this
manuscript. No independent human peer review is claimed.


\begin{thebibliography}{9}

\bibitem{BC}
A.~Bristiel and P.~Caputo,
\emph{Entropy inequalities for random walks and permutations},
Ann. Inst. Henri Poincar\'e Probab. Stat. \textbf{60} (2024), 54--81.
\href{https://doi.org/10.1214/22-AIHP1267}{doi:10.1214/22-AIHP1267}.
Numbering follows
\href{https://arxiv.org/abs/2109.06009v3}{arXiv:2109.06009v3}.

\bibitem{FI}
R.~L. Frank and P.~Ivanisvili,
\emph{The sharp log Sobolev inequality on finite cycles},
\href{https://arxiv.org/abs/2605.29035v1}{arXiv:2605.29035v1} (2026).

\end{thebibliography}
\end{document}